\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Hc}{H}
\newcommand{\TT}{\mathcal T}
\newcommand{\ham}{\mathrm{ham}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lb}{\log_2}

\title{When Is the Capacity Formula for Deep\\ Threshold Networks Asymptotically Exact?}
\hypersetup{pdftitle={When Is the Capacity Formula for Deep Threshold Networks Asymptotically Exact?},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The capacity of a layered network of linear threshold gates is the binary logarithm of the number of functions it can compute when all weights and thresholds vary. For layer sizes $n_1,\dots,n_L$ it is known to be, up to a constant factor, the cubic polynomial $\Phi=\sum_{k=1}^{L-1}\min(n_1,\dots,n_k)\,n_kn_{k+1}$, if no layer is exponentially wide compared with an earlier one. Whether the formula is asymptotically tight, with constant $1$, was stated as an open question. We prove:
\begin{itemize}[leftmargin=1.5em]
\item The capacity is $(1+o(1))\Phi$ if $\log_2n_k=o(n_j)$ for all layers $j<k<L$ and $1+\log_2L=o(n_j)$ for all $j<L$, uniformly in $j$ and $k$. The depth may grow, bottlenecks are allowed, and there is no condition on the number of outputs. For equal widths $n$ and $\log L=o(n)$ the capacity is $(1+o(1))(L-1)n^3$.
\item For very wide layers the constant can be smaller than $1$. With $n$ inputs, $\lfloor2^{cn}\rfloor$ hidden units, $0<c<1$, and $p$ outputs with $p/n\to\infty$, the capacity is $(1-c+o(1))\Phi$. For $c<1/18$ and $p=n^2$ this lies in the range in which the formula is known to hold up to a constant factor.
\item If $n_k\le2^{\min(n_1,\dots,n_k)}$ for all $k<L$ and all these minima tend to infinity, then the capacity can be $(1+o(1))\Phi$ only if $\sum_kn_kn_{k+1}\log_2n_k=o(\Phi)$.
\end{itemize}
That the constant is smaller than $1$ for one family of layer sizes is also proved in Lean~4.
\end{abstract}

\section{Introduction}

A linear threshold gate with $n$ inputs computes a function $x\mapsto h(\langle a,x\rangle+b)$, where $h(t)=1$ for $t\ge0$ and $h(t)=0$ otherwise. How many functions can a network of such gates compute? For one gate on the cube $\{0,1\}^n$ the binary logarithm of this number is $(1+o(1))n^2$~\cite{Z}. For a layered network with $n_1$ inputs, layers of $n_2,\dots,n_L$ gates and full connections between neighbouring layers, let $C(n_1,\dots,n_L)$ be the binary logarithm of the number of functions $\{0,1\}^{n_1}\to\{0,1\}^{n_L}$ that it computes. This number is called the \emph{capacity} of the network. It is a lower limit for the number of bits that are needed to store the function of a network in the worst case, whatever the encoding is.

In~\cite{BV} it is shown that the capacity is, up to a constant factor, given by the formula
\begin{equation}\label{phi}
\Phi=\Phi(n_1,\dots,n_L)=\sum_{k=1}^{L-1}\min(n_1,\dots,n_k)\,n_k\,n_{k+1},
\end{equation}
if
\begin{equation}\label{cond}
n_j>18\lb(Ln_k)\qquad\text{for all }1\le j<k\le L .
\end{equation}
The upper bound holds with constant $1$. Section~14.2 of~\cite{BV} asks: ``Is this formula asymptotically tight?'', that is, whether $C=(1+o(1))\Phi$ as some or all of the layer sizes grow. In~\cite{BV} this is shown for one hidden layer and one output unit, if $\log n_2=o(n_1)$.

We answer the question for all sizes in which no hidden layer is exponentially wide compared with an earlier layer and $\log L$ is small compared with every layer except the output layer (Theorem~\ref{tight}). We also show that a condition of this kind is needed: in the full range~\eqref{cond} the constant factor cannot be replaced by $1+o(1)$ (Theorem~\ref{wide}). Theorem~\ref{nec} gives a necessary condition for tightness for all sizes with $n_k\le2^{\min(n_1,\dots,n_k)}$ for $k<L$, which includes the range~\eqref{cond}. To our knowledge these results are new.

\paragraph{Idea.} For the lower bound in Theorem~\ref{tight} one has to choose the threshold functions of nearly all gates independently and still get different network functions. A few input bits select a layer and one gate in it. Every gate that can be selected has weights that are the sum of a large fixed part and a small free part. The fixed part normally decides the output. So the first layers carry a fixed, rich set of states forward, whatever the free parts are. In the selected layer the fixed part of the selected gate is tied on many of these states, so there its output shows the free part, and a separate channel carries this one bit to an output. The reserved bits and gates are a vanishing share of every layer except the output layer.

For Theorem~\ref{wide}, note that a layer of $m=2^{cn}$ gates takes at most $2^n$ different states. On $2^n$ points in dimension $m$ there are at most about $2^{m(n-\log_2m)}$ threshold functions, which gives the factor $1-c$ for each output.

\section{Notation and facts used}

Let $\Hc=\{0,1\}$, and let $[P]$ be $1$ if $P$ holds and $0$ otherwise. (Inputs in $\{-1,1\}$ are affinely equivalent.) For a finite set $S\subset\mathbb R^n$ let $\TT(S)$ be the set of threshold functions on $S$, that is, the restrictions to $S$ of the functions $h(g)$ with $g$ affine, and let $C(S)=\lb|\TT(S)|$. Put $d_k=\min(n_1,\dots,n_k)$, so $\Phi=\sum_{k<L}d_kn_kn_{k+1}$. We use the following facts.

\begin{enumerate}[label=(F\arabic*),leftmargin=3em]
\item\label{F1} \cite[Proposition 5.2]{BV} $C(n_1,\dots,n_L)\le\Phi$ if $n_1,\dots,n_{L-1}\ge4$.
\item\label{F2} \cite[Lemma 2.7]{BV} $|\TT(S)|\le2\sum_{i\le n}\binom{|S|-1}i$ for finite $S\subset\mathbb R^n$. Consequently, if $1\le n\le R$ and $|S|\le R$ for an integer $R$, then $C(S)\le1+n\lb(eR/n)$. For $n\le R-1$ use $\sum_{i\le n}\binom{R-1}i\le(e(R-1)/n)^n$. For $n=R$ use $|\TT(S)|\le2^R$ and $1+R\lb e\ge R$.
\item\label{F3} \cite{Z} $C(\Hc^b)\ge(1-\omega(b))b^2$ with $\omega(b)\to0$. We take $\omega$ nonincreasing with $\omega\le1$, and extend it to real arguments $\ge1$ as a nonincreasing function.
\item\label{F4} \cite[Theorem 6.1]{BV} If $u_1,\dots,u_q$ are linearly independent and $V_1,\dots,V_q$ are finite sets, then, with direct sums $u_i\oplus V_i=\{(u_i,v):v\in V_i\}$,
\[
\Bigl|\TT\Bigl(\bigcup_iu_i\oplus V_i\Bigr)\Bigr|\ge|\TT(V_1)|\prod_{i\ge2}(|V_i|+1).
\]
\item\label{F5} Let $S$ be finite and let $p,g$ be affine. For all sufficiently large $K$ and all points of $S$, $h(Kp+g)$ is $1$ where $p>0$, $0$ where $p<0$, and $h(g)$ where $p=0$.
\item\label{F6} If $S'\subset S$, then the restriction $\TT(S)\to\TT(S')$ is onto. Coordinates that are constant on $S$, or affine functions of the other coordinates on $S$, can be dropped without a change of $|\TT(S)|$.
\end{enumerate}

\begin{lemma}\label{rich}
Let $q\ge1$ and $b\ge1$. If $S$ contains the points $(u_i,v)$ for $i=1,\dots,q$ and all $v\in\Hc^b$, with $u_1,\dots,u_q$ linearly independent, then $C(S)\ge C(\Hc^b)+(q-1)b$. If $S$ contains a copy of $\Hc^b$, then $C(S)\ge C(\Hc^b)$.
\end{lemma}
\begin{proof}
Use~\ref{F6}, and~\ref{F4} with $V_i=\Hc^b$ and $\lb(2^b+1)\ge b$.
\end{proof}

\section{No exponentially wide hidden layer}

For sizes $n_1,\dots,n_L$ let
\[
\eps=\max\Bigl(\max_{1\le j<k\le L-1}\frac{\lb n_k}{n_j},\ \max_{1\le j\le L-1}\frac{1+\lb L}{n_j}\Bigr),
\]
where the first maximum is $0$ if $L=2$.

\begin{theorem}\label{tight}
There is an absolute constant $K_0$ such that for all $L\ge2$ and all sizes with $\eps<1/K_0$
\[
\Bigl(1-K_0\,\eps-\omega\Bigl(\frac1{2\eps}\Bigr)\Bigr)\Phi\le C(n_1,\dots,n_L)\le\Phi .
\]
So $C(n_1,\dots,n_L)=(1+o(1))\Phi$ along every sequence of networks with $\eps\to0$, where $L$ may vary.
\end{theorem}

There is no condition on $n_L$. Since $1\le\eps n_j$, all $n_j$ with $j\le L-1$ tend to infinity if $\eps\to0$.

\begin{corollary}
\begin{enumerate}[(a)]
\item Equal widths: $C(n,\dots,n)=(1+o(1))(L-1)n^3$ for $n\to\infty$ and $\log L=o(n)$.
\item Three layers of weights: if $n_1,n_2,n_3\to\infty$, $\log n_2=o(n_1)$ and $\log n_3=o(\min(n_1,n_2))$, then for arbitrary $n_4$
\[
C(n_1,n_2,n_3,n_4)=(1+o(1))\bigl(n_1^2n_2+\min(n_1,n_2)\,n_2n_3+\min(n_1,n_2,n_3)\,n_3n_4\bigr).
\]
\item If $L$ is fixed, and $n_1,\dots,n_{L-1}$ tend to infinity and are bounded by fixed powers of each other, then $C=(1+o(1))\Phi$, for sizes in any order.
\end{enumerate}
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{tight}]
The upper bound is~\ref{F1}, as $n_j\ge1/\eps\ge4$ for $j\le L-1$ if $K_0\ge4$. For $L=2$ the outputs are independent, so $C=n_2C(\Hc^{n_1})$, and~\ref{F3} suffices, since $n_1\ge1/\eps$. Let $L\ge3$ and $\eps<1/34$. We construct networks.

\paragraph{Layout.} Put $l=\lceil\lb L\rceil$. For $j\le L-1$ let $\lambda_j=\max_{j<k\le L-1}\lceil\lb n_k\rceil$, with $\lambda_{L-1}=0$, and $r_j=l+3+3\lambda_j$. Then $\lambda_j\le\eps n_j+1\le2\eps n_j$, $l\le1+\lb L\le\eps n_j$ and $3\le3\eps n_j$, so $r_j\le10\,\eps n_j$. The numbers $\lambda_j$ are nonincreasing in $j$. Let
\[
b_j=\min_{i\le j}(n_i-r_i),\qquad q_j=n_j-r_j-b_j\ge0 .
\]
So $q_1=0$, $b_j$ is nonincreasing in $j$, and $(1-10\eps)d_j\le b_j\le d_j$. Layer $j$, for $1\le j\le L-1$, consists of
\begin{itemize}
\item the \emph{mode} $\mu$ ($l$ bits), the single bits $\varrho,\sigma,\chi$, the \emph{address} $\alpha$ ($\lambda_j$ bits), and two blocks $A$ and $B$ of $\lambda_j$ bits each;
\item the set $U_j$ of the \emph{free} units $v_1,\dots,v_{b_j}$ and $o_1,\dots,o_{q_j}$, so $|U_j|=n_j-r_j$.
\end{itemize}
Fix distinct codes in $\Hc^l$ for the modes $1,\dots,L-1$. For $1\le j\le L-2$ we have $2^{\lambda_j}\ge n_{j+1}$. So we can fix distinct addresses $a(u)\in\Hc^{\lambda_j}$ for $u\in U_{j+1}$, and distinct codes $c_{j+1}(i)\in\Hc^{\lambda_j}$ for $i\le q_{j+1}$. Let $X_j$ be the block $A$ for even $j$ and the block $B$ for odd $j$. For a fixed vector $c\in\Hc^s$ the Hamming distance $\ham(x,c)$ is an affine function of $x\in\Hc^s$. This is used throughout.

\paragraph{Valid inputs.} In layer 1, an input of mode $t\in\{1,\dots,L-1\}$ has $\mu$ equal to the code of $t$, $\varrho=[t=1]$, $\sigma=\chi=0$, and arbitrary $\alpha,A,B,v$.

\paragraph{The units of layer $j+1$, for $1\le j\le L-2$.} All arguments are values of layer $j$.
\begin{enumerate}[(1)]
\item $\mu$ is copied, and $\alpha,A,B$ are copied, truncated to their first $\lambda_{j+1}$ bits. Further, $\varrho=[\mu=\text{code of }j+1]$ and $\sigma=[\mu=\text{code of }j]$.
\item $\chi=h\bigl(\sum_{u\in U_j}u+N\sigma+2N\chi-(N+1)\bigr)$ with $N=\max(1,|U_j|)$. If $\sigma=\chi=0$, this is $0$. If $\chi=1$, it is $1$. If $\sigma=1$ and $\chi=0$, it is the OR of the units in $U_j$.
\item A free unit $u\in U_{j+1}$ has an arbitrary affine function $g_u$ of layer $j$, and a \emph{duty} $p_u$. For $u=v_c$ it is $p_u=v_c-1$, which is possible since $b_{j+1}\le b_j$. For $u=o_i$ it is $p_u=-\ham(X_{j+1},c_{j+1}(i))$, with the block $X_{j+1}$ of layer $j$. So $p_u$ is a nonpositive integer. With $s_u=\ham(\alpha,a(u))$ and constants $1\ll K\ll D$ that depend on $g_u$ let
\[
u=h\Bigl(D\,p_u+\tfrac D2(1-\varrho)-K\,s_u+g_u\Bigr).
\]
This is one threshold function of layer $j$. As in~\ref{F5}, if $K>\max|g_u|$ and $D/2>K\lambda_j+\max|g_u|$, with maxima over $\Hc^{n_j}$, then
\begin{itemize}
\item for $\varrho=0$, $u=[p_u=0]$, whatever $g_u$ and $\alpha$ are. So $v_c$ is copied and $o_i=[X_{j+1}=c_{j+1}(i)]$. We say that layer $j+1$ \emph{transports}.
\item for $\varrho=1$, $u=h(g_u)$ if $p_u=0$ and $\alpha=a(u)$, and $u=0$ otherwise. We say that layer $j+1$ \emph{reads}.
\end{itemize}
\end{enumerate}

\paragraph{The output layer.} Output $0$ is the unit of item (2) with $j=L-1$. The outputs $w=1,\dots,n_L-1$ are $h(g_w)$ with arbitrary affine functions $g_w$ of layer $L-1$.

\paragraph{Transported states.} Consider a valid input of mode $t$. For $j<t$ layer $j$ has $\varrho=0$: for $j=1$ by validity, and for $j\ge2$ since there $\varrho=[\text{mode}=j]$. So the layers $2,\dots,t$ only transport, and the state $y^{(t)}$ of layer $t$ does not depend on any function $g_u$ or $g_w$. In it $\mu,\varrho,\sigma,\chi$ are constant, $A,B,v$ are truncations of the input blocks, and, if $t\ge2$, $o_i=[X_t=c_t(i)]$ with the block $X_t$ of layer $t-1$. For each value of $\alpha$ all input values of $A,B,v$ occur.

\paragraph{Reading.} Let $t\le L-2$. Layer $t$ has $\varrho=1$. So in layer $t+1$ only the free unit $u$ whose address $a(u)$ equals $\alpha$ of layer $t$ can be $1$, and it equals $h(g_u(y^{(t)}))$ if $p_u(y^{(t)})=0$. The bit $\sigma$ of layer $j\ge2$ is $[\text{mode}=j-1]$, and it is $0$ in layer $1$. So $\sigma=0$ in the layers $j\le t$, and $\chi=0$ in the layers $j\le t+1$. In layer $t+1$ we have $\sigma=1$, so $\chi$ in layer $t+2$ (output $0$ if $t=L-2$) is the OR of $U_{t+1}$. In later layers $\sigma=0$, so $\chi$ is copied up to output $0$. Hence the network function determines, for each $t\le L-2$ and $u\in U_{t+1}$, the restriction of $h(g_u)$ to
\[
S_{t,u}=\{y^{(t)}:\ \text{valid input of mode $t$, address $\alpha$ of layer $t$ equal to $a(u)$, and }p_u(y^{(t)})=0\}.
\]
In mode $L-1$ the outputs $w\ge1$ show $h(g_w)$ on the set $S_{L-1}$ of the states $y^{(L-1)}$ of valid inputs of mode $L-1$ with $\alpha=0$.

\paragraph{Counting.} The functions $g_u$ and $g_w$ can be chosen independently, the network function determines all the restrictions above, and each restriction can be any threshold function on its set. Therefore
\begin{equation}\label{count}
C(n_1,\dots,n_L)\ge\sum_{t=1}^{L-2}\sum_{u\in U_{t+1}}C(S_{t,u})+(n_L-1)\,C(S_{L-1}).
\end{equation}

\paragraph{The sets $S_{t,u}$.} Let $b=b_t$ and $q=q_t$. The condition $p_u=0$ fixes either one bit $v_c=1$, or the block $X_{t+1}$ of layer $t$. This is not the block $X_t$ that determines the units $o_i$. For $i=1,\dots,q$ choose the block $X_t$ of layer $t-1$ equal to $c_t(i)$. Then $(o_1,\dots,o_q)$ is the unit vector $e_i$, the block $X_t$ of layer $t$ is a function of $i$, the block $X_{t+1}$ can be held constant, and $v$ still ranges over a cube of dimension $b'\in\{b-1,b\}$. The vectors $u_i$ that consist of the block $X_t$ and $e_i$ are linearly independent. By Lemma~\ref{rich} and~\ref{F6}, $C(S_{t,u})\ge C(\Hc^{b'})+(q-1)b'$, also for $q=0$. The same holds for $S_{L-1}$ with $b'=b_{L-1}$. We have $b'+q\ge n_t-r_t-1\ge(1-11\eps)n_t$ and $b'\ge(1-10\eps)d_t-1\ge(1-11\eps)d_t$, as well as $b'\le d_t\le\eps d_tn_t$. With~\ref{F3} it follows that, for $S=S_{t,u}$ and for $S=S_{L-1}$ with $t=L-1$,
\begin{equation}\label{cap}
C(S)\ge(1-\omega(b'))\,b'(b'+q)-b'\ge(1-\omega(b')-23\eps)\,d_tn_t .
\end{equation}
Here $b'\ge(1-11\eps)/\eps\ge1/(2\eps)$, because $d_t\ge1/\eps$ and $\eps\le1/22$.

\paragraph{The sum.} We have $|U_{t+1}|\ge(1-10\eps)n_{t+1}$. The one output lost in~\eqref{count} costs at most $d_{L-1}n_{L-1}\le d_{L-2}n_{L-1}\le\eps\,d_{L-2}n_{L-2}n_{L-1}\le\eps\,\Phi$, since $1\le\eps n_{L-2}$. So~\eqref{count} and~\eqref{cap} give $C(n_1,\dots,n_L)\ge(1-\omega(\frac1{2\eps})-34\eps)\Phi$, and $K_0=34$ suffices.
\end{proof}

A script in~\cite{REPO} builds a network of this kind for the sizes $(22,18,7,4)$, with $(b_1,b_2,b_3)=(2,2,1)$, $(q_1,q_2,q_3)=(0,2,1)$, explicit weights and random functions $g$. It checks the transport to layer~2, and the read-out of every free unit for all values of $A,B,v$, with the unused address bits equal to $0$.

\section{Very wide layers}

\begin{theorem}\label{wide}
Let $0<c<1$, $m=\lfloor2^{cn}\rfloor$ and $p=p(n)$ with $p/n\to\infty$. Then $C(n,m,p)=(1-c+o(1))\,nmp$ as $n\to\infty$, while $\Phi=n^2m+nmp=(1+o(1))\,nmp$. If $c<1/18$ and $\log p=o(n)$, for example $p=n^2$, then the size conditions~\eqref{cond} hold for all large $n$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} The first layer of gates has at most $2^{n^2m}$ choices, by~\ref{F1} with $L=2$. Its image $S\subset\Hc^m$ has at most $2^n$ points, and $m\le2^n$. By~\ref{F2}, $C(S)\le1+m\lb(e2^n/m)=(1-c+o(1))\,nm$ for each output. So $C(n,m,p)\le n^2m+p\,(1-c+o(1))\,nm$, and $n^2m=o(nmp)$.

\emph{Lower bound.} Let $s=\lceil\lb m\rceil$, $b=n-s$ and $q=m-b$, which is between $1$ and $2^s$ for large $n$. Write the input as $(x,v)\in\Hc^s\times\Hc^b$. The hidden layer copies $v$ and computes $o_i=[x=c(i)]$ for $i\le q$, with distinct codes $c(i)\in\Hc^s$. These are threshold functions. The image contains $(e_i,v)$ for all $i\le q$ and $v\in\Hc^b$. The outputs can be chosen freely on it. So Lemma~\ref{rich} gives $C(n,m,p)\ge p\,(q-1)\,b=(1-c+o(1))\,nmp$.

\emph{Size conditions.} For large $n$ we have $18\lb(3m)\le18cn+29<n$. Further, $18\lb(3p)=o(n)$, and this is also below $m$.
\end{proof}

If $p/n\to\beta$ with $0<\beta<\infty$, the same upper bound gives $\limsup C/\Phi\le(1+(1-c)\beta)/(1+\beta)<1$.

\begin{theorem}\label{nec}
If $n_k\le2^{d_k}$ for all $k\le L-1$, then
\[
C(n_1,\dots,n_L)\le\sum_{k=1}^{L-1}n_{k+1}\bigl(1+n_k(d_k-\lb n_k+\lb e)\bigr).
\]
Consequently, along a sequence with this property and $d_{L-1}\to\infty$, $C=(1+o(1))\Phi$ implies $\sum_{k=1}^{L-1}n_kn_{k+1}\lb n_k=o(\Phi)$.
\end{theorem}

\begin{proof}
Choose the maps layer by layer. Given the earlier maps, the set of values of layer $k$ has at most $2^{d_k}$ points, and by~\ref{F2} each unit of layer $k+1$ has at most $2^{1+n_k\lb(e2^{d_k}/n_k)}$ choices. For the second statement note that $\sum_kn_{k+1}(1+n_k\lb e)\le3\sum_kn_kn_{k+1}\le(3/d_{L-1})\Phi=o(\Phi)$.
\end{proof}

\paragraph{Scope.} The statements on the constant are asymptotic. If $\log n_k$ for a hidden layer $k$ is not small compared with some earlier $n_j$, or $\log L$ is not small compared with some $n_j$, $j<L$, then the exact constant is open in general.

\section{Formal proof for one family of sizes}

The failure of the formula with constant $1$ is also proved in Lean~4 with Mathlib, with the standard axioms only~\cite{REPO}. The sizes are $n=40k$ inputs, $2^k$ hidden units and $n^2$ outputs. For every $k\ge10$ these sizes satisfy the conditions~\eqref{cond}, and
\[
C(n,2^k,n^2)\le\Bigl(1-\frac1{60}\Bigr)\Phi ,
\]
so $C/\Phi$ does not tend to $1$ along this family. The proof in Lean uses the VC dimension of half-spaces and the Sauer-Shelah lemma for the count of threshold functions. Not formalized are Theorem~\ref{tight}, Theorem~\ref{nec}, and in Theorem~\ref{wide} the lower bound, the constant $1-c$ and general $c$ and $p$.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}